\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,textwidth=6.42in,textheight=9.0in,centering,headheight=15pt,headsep=18pt,footskip=28pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,xcolor}
\definecolor{ink}{RGB}{22,56,84}
\definecolor{accent}{RGB}{7,91,85}
\usepackage[unicode,bookmarksnumbered,colorlinks,linkcolor=ink,citecolor=accent,urlcolor=accent,
pdfauthor={Ruiqing Yan, Ting Gan},pdftitle={The capacity of the complementary depolarizing channel and the onset of a private-capacity gap}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\tr}{\operatorname{tr}}

\newcommand{\diag}{\operatorname{diag}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\Ic}{I_{\rm c}}
\newcommand{\HH}{\mathcal H}

\allowdisplaybreaks[2]
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink} The capacity of the complementary depolarizing\\[.18em]
channel and the onset of a private-capacity gap\par}
\vspace{.6em}
{\large Ruiqing Yan \qquad Ting Gan\par}
 \vspace{.22em}
 {\small School of Computer Science, Wuhan University\par}
\end{center}

\begin{abstract}
Let $B_t$ be the qubit depolarizing channel with Bloch multiplier $t$ and
let $E_t$ be its complementary channel. For $0\le t\le 0.71$ we prove
that $Q(E_t)$ equals the entropy of the Pauli error distribution minus
one bit. The maximally mixed input is the unique optimizer at
every block length. For some parameters in this range, $B_t$ has
positive quantum capacity, so $E_t$ is nondegradable.
We also prove $P(E_t)-Q(E_t)=Q(B_t)$ and its finite-block analogue.
For any prescribed number of uses, one can choose $t$ so that the
private information per use equals $Q(E_t)$ at every length up to
that number, yet $P(E_t)>Q(E_t)$. A symmetric
side channel preserves the quantum capacity and transfers the gap
identity to the assisted setting.
The proof compares relative entropies to a fixed product reference in the
presence of arbitrary quantum memory. A Bell-basis determinant identity
and the Golden--Thompson inequality reduce the comparison to a
one-variable curvature bound.
\end{abstract}

\section{An identity at every block length}

Write $P_0=I,P_1=X,P_2=Y,P_3=Z$ for the Pauli matrices. Put
\[
 a=\frac{1+3t}{4},\qquad b=\frac{1-t}{4},\qquad
 \pi=(a,b,b,b),\qquad h=H(\pi)-1 .
\]
The channel $B_t(\rho)=t\rho+(1-t)I\tr(\rho)/2$ and its complement
$E_t$ have common isometry
$V_t=\sum_{j=0}^3\sqrt{\pi_j}P_j\otimes |j\rangle$.
The total probability of a nonidentity Pauli is $q=3b$.
Capacities and entropies are in bits. For a channel $M$ write
\begin{align*}
 \Ic(\rho,M)&=S(M\rho)-S(M^c\rho),&
 Q_n(M)&=\max_\rho\Ic(\rho,M^{\otimes n}),\\
 P_n(M)&=\max_{\{p_x,\rho_x\}}\!
 \left\{\chi(X:M^{\otimes n})-\chi(X:(M^c)^{\otimes n})\right\}.
\end{align*}
Neither finite-block quantity is divided by $n$. The regularized
limits of $Q_n/n$ and $P_n/n$ give the unassisted quantum and
private classical capacities~\cite{Devetak}.

\begin{theorem}\label{th:main}
Let $0\le t\le 71/100$. At every block length $n\ge1$,
\begin{equation}\label{eq:q}
 Q_n(E_t)=n h,\qquad P_n(E_t)=n h+Q_n(B_t).
\end{equation}
The maximizer for $Q_n(E_t)$ is uniquely $I/2^n$. In particular,
\[
 \boxed{Q(E_t)=h,\qquad P(E_t)-Q(E_t)=Q(B_t).}
\]
\end{theorem}

For $t\le 2/3$, the capacity formulas follow from antidegradability of
$B_t$, degradability of $E_t$ and covariance~\cite{CRS,DS}. We also
prove uniqueness in this region and extend both formulas to
$2/3<t\le 71/100$, or equivalently $0.2175\le q<1/4$.
Leung and Watrous~\cite{LW} proved strict
positivity of the complementary capacity for every nonconstant
complement in this family. The formula above determines its value
throughout an interval extending beyond the cloning point.

The private-information calculation uses the covariant orbit argument
also used for low-noise Pauli channels in~\cite{Low}. Here the quantum
capacity calculation concerns the complement with four-dimensional output
in a different noise regime. The comparison needed below holds with
a quantum memory of any dimension. Its reference input is fixed.
Allowing an arbitrary correlated reference in its place would change
the assertion.

\begin{corollary}\label{cor:delay}
Let $q_*=\sup\{q:Q(B_{1-4q/3})>0\}$ in $0\le q\le 3/4$.
Within $0.2175\le q\le 1/4$, the gap $P(E_t)-Q(E_t)$ is positive
precisely for $q<q_*$. In particular it is positive throughout
$[0.2175,0.22139222]$ by the positive-capacity result reported in~\cite{Goel}. For every $m\ge1$ there is
a nonempty interval immediately below $q_*$ on which
\[
 \frac{P_j(E_t)}{j}=Q(E_t)=h<P(E_t)
 \quad\text{for every }1\le j\le m.
\]
\end{corollary}

\begin{proof}
Quantum capacity is monotone in $q$ here by degradation, and strict
positivity is open by the continuous finite-block witnesses. The
cloning bound gives $q_*\le1/4$. Equation~\eqref{eq:q} transfers the
unbounded-block-length theorem for the depolarizing channel
\cite[Theorem 3]{Low} directly to the displayed identity, since
$q_*>0.2175$. The previously known Gaussian lower bound
$3(2-\sqrt2)/8$ quoted in~\cite[Section I.B]{Low} would also suffice
for a nonempty overlap.
\end{proof}

In particular, a finite number of exact private-information
optimizations cannot certify equality of the two operational
capacities throughout this fixed-dimensional family. This differs
from just failing to recover the full size of a gap at short lengths.
The value of $q_*$ itself is not determined by this transfer.

\section{A one-site comparison and its consequences}

Let $W$ be a state on a qubit and a finite memory $\HH$, put
$\rho=\tr_2 W$ where the subscript denotes the qubit, and set
$W_0=I_2/2\otimes\rho$. In expressions involving $W$ we suppress
identity channels on the memory. Write
\[
 D_Y(W)=D(YW\Vert YW_0),\qquad D_{\rm in}(W)=D(W\Vert W_0).
\]
\begin{lemma}\label{lem:local}
For all such $W$ and $0\le t\le 71/100$,
\begin{equation}\label{eq:local}
 D_{E_t}(W)-D_{B_t}(W)\ \ge\ \frac{1}{400}D_{\rm in}(W).
\end{equation}
\end{lemma}

We prove the lemma in the next two sections. First we explain why a
comparison with this specific reference suffices.

\begin{proof}[Proof of Theorem~\ref{th:main}]
On $W_0$ the outputs are $\diag(\pi)\otimes\rho$ and
$I_2/2\otimes\rho$. The diagonal blocks of $E_t W$ are exactly
$\pi_j\rho$. Thus in bits
\begin{equation}\label{eq:switch}
 D_{E_t}-D_{B_t}=h-S(E_t\mid\HH)+S(B_t\mid\HH).
\end{equation}
For an arbitrary input $\sigma$ replace $B_t$ by $E_t$ one site at
a time in increasing index order. In the $i$th change take as memory
all the other outputs, denoted by $Y_i=E_{<i}B_{>i}$, leaving the
input at $i$ untouched until the comparison. By data processing and
strong subadditivity,
\[
 D_{\rm in}(W_i)\ge D_{B_t}(W_i)=1-S(B_i\mid Y_i)
 \ge 1-S(B_i\mid B_{>i}).
\]
Summing~\eqref{eq:switch} telescopes. We obtain
\begin{equation}\label{eq:stability}
 \Ic(\sigma,E_t^{\otimes n})
 \le nh-\frac{n-S(B_t^{\otimes n}\sigma)}{400}.
\end{equation}
The maximally mixed input attains $nh$. For $t>0$, equality forces
a maximally mixed $B_t^{\otimes n}$ output, hence a maximally mixed input by
linear invertibility. For $t=0$ the receiver is constant and
$\Ic(\sigma,E_0^{\otimes n})=S(\sigma)$.

For an ensemble of average $\bar\sigma$, the private objective for
$E_t^{\otimes n}$ is
\[
 \Ic(\bar\sigma,E_t^{\otimes n})
 +\sum_x p_x\Ic(\sigma_x,B_t^{\otimes n}).
\]
It is at most $nh+Q_n(B_t)$. Take a maximizing input for $Q_n(B_t)$
and its uniform Pauli orbit. The average is maximally mixed and the
conditioned coherent informations coincide by covariance, so
the upper bound is attained. Conversely every optimal ensemble must
have this average and every positive-weight letter must attain
$Q_n(B_t)$. Regularizing gives the capacity claims.
\end{proof}

\section{The Bell-basis determinant identity}

Use natural logarithms in the proof of Lemma~\ref{lem:local}. All
terms then have the same conversion factor. It suffices to work at
$t=71/100$. When $t$ decreases, $B_t$ is degraded, whereas the old
complement is a degradation of the new one. To see the second
assertion, dilate the additional depolarization and discard its
environment from the composite environment. Equivalence of
Stinespring complements gives the claim for the chosen Pauli
realizations. Data processing now applies with the memory present.

Restrict to the support of $\rho$. Write
\[
 \Omega=I_2\otimes\rho,\qquad A=2W,\qquad X=A-\Omega,\qquad
 c=b/a,\qquad H_u=(\Omega+uI)^{-1/2}X(\Omega+uI)^{-1/2}.
\]
We have $\tr_2 X=0$. The matrices $A,\Omega$ have equal trace two.
For equal-trace positive matrices we use
$D(Y\Vert Z)=\tr Y(\ln Y-\ln Z)$ without normalizing. In particular,
\begin{equation}\label{eq:db}
 2D_{B_t}(W)=D(\Omega+tX\Vert\Omega),\qquad
 2D_{\rm in}(W)=D(A\Vert\Omega).
\end{equation}

For $Z>0$, if $\tr(Y-Z)f(Z)=0$ for every scalar function $f$, then
\begin{equation}\label{eq:det}
 D(Y\Vert Z)=-\int_0^\infty
 \ln\frac{\det(Y+sI)}{\det(Z+sI)}\,ds .
\end{equation}
This follows by integrating the scalar logarithms of the eigenvalues.
The trace terms cancel at infinity and $\tr Y\ln Z=\tr Z\ln Z$.
The logarithmic singularity at zero is integrable. The condition
holds for $(A,\Omega)$ and for the two environment outputs.

For a qubit block matrix $L$ define a matrix of four by four blocks by
\[
 \mathcal L(L)_{ij}=\tfrac12\tr_2\big[(P_i\otimes I)L(P_j\otimes I)\big].
\]
This is $L$ tensored with an extra qubit identity, expressed in the
orthonormal Bell basis obtained by vectorizing $P_i/\sqrt2$.
In particular it is a unital $*$-homomorphism with
$\det\mathcal L(L)=(\det L)^2$ and
$\mathcal L(L)_{00}=\tr_2 L/2$. If
$D_\pi=\diag(\sqrt a,\sqrt b,\sqrt b,\sqrt b)\otimes I$, then
\[
 E_t W=D_\pi\mathcal L(A)D_\pi,\qquad E_t W_0=\diag(\pi)\otimes\rho.
\]

Set $s=bu$ in~\eqref{eq:det} for the environment. After whitening
by $(E_t W_0+buI)^{-1/2}$ the determinant ratio is
\[
 \det(I+F Z_u F),\qquad
 Z_u=\mathcal L(H_u),\qquad
 F=\diag\big((\rho+uI)^{1/2}(\rho+cuI)^{-1/2},I,I,I\big).
\]
Only the block with label zero has a distinct scaling. Define
\[
 D_u=(1-c)u(\rho+cuI)^{-1},\qquad
 Q_u=\tfrac12\tr_2\big[H_u^2(I+H_u)^{-1}\big]\succeq0 .
\]
Since $(Z_u)_{00}=0$, the $00$ block of $(I+Z_u)^{-1}$ equals
$I+Q_u$. The matrix determinant lemma gives
\begin{align}
 \det(I+F Z_u F)
 &=\det(I+Z_u)\det\!\left[I+(I+Z_u)^{-1}Z_u(F^2-I)\right]\notag\\
 &=\det(I+H_u)^2\det\!\left(I-D_u^{1/2}Q_uD_u^{1/2}\right).
 \label{eq:split}
\end{align}
The last factor is the determinant of a positive definite matrix
for every $u>0$. Indeed one may replace $F^2-I$ by
$\alpha(F^2-I)$ for $0\le\alpha\le1$. After congruence by the inverse
of the corresponding $F$, the left matrix is $F^{-2}+Z_u$ along
this path. It stays positive since it is bounded below by its value
at $\alpha=1$. Thus no eigenvalue of $I-\alpha D_u^{1/2}Q_uD_u^{1/2}$
crosses zero.

Using $-\ln(1-x)\ge x$ on $[0,1)$ in~\eqref{eq:split} yields
\begin{align}
 2 D_{E_t}(W)
 &\ge 4b D(A\Vert\Omega)+2b\int_0^\infty\tr D_u Q_u\,du \notag\\
 &=4b D(A\Vert\Omega)+b\int_0^\infty
 \tr\!\left[\big((\Omega+cuI)^{-1}-(\Omega+uI)^{-1}\big)
 X(A+uI)^{-1}X\right]du .
 \label{eq:de}
\end{align}
Here the first term uses~\eqref{eq:det} on $A,\Omega$. The second
uses $I+H_u=(\Omega+uI)^{-1/2}(A+uI)(\Omega+uI)^{-1/2}$.
No simultaneous diagonalization of $A$ and $\Omega$ has been used.

\section{Reduction to scalar curvature}

Let $\mu_i$ and $\lambda_j$ be the eigenvalues of $\Omega$ and $A$
respectively, and write $p_{ij}=|\langle i|j\rangle|^2$ for the
squared overlaps of the two eigenbases. Define
\[
 d(z)=z\ln z-z+1,\qquad \ell(z)=\frac{\ln z}{z-1},\qquad \ell(1)=1.
\]
In a sum over $i,j$ write $z=\lambda_j/\mu_i$. Then
$D(A\Vert\Omega)=\sum_{ij}p_{ij}\mu_i d(z)$.
Since $\langle i|X|j\rangle=(\lambda_j-\mu_i)\langle i|j\rangle$,
the integral in~\eqref{eq:de} equals
\[
 \sum_{ij}p_{ij}\mu_i(z-1)^2\big[\ell(cz)-\ell(z)\big].
\]
Indeed
$\int_0^\infty((1+cv)(z+v))^{-1}dv=\ell(cz)$ for $z>0$.
At $z=0$ the difference is interpreted as $\ln(1/c)$.

For the receiver we use the opposite bound
\begin{equation}\label{eq:gt}
 D((1-t)\Omega+tA\Vert\Omega)
 \le\sum_{ij}p_{ij}\mu_i d(1-t+tz).
\end{equation}
To verify it, set $L=(1-t)\Omega+tA$. Golden--Thompson gives
\[
 \tr e^{-sL}\le \tr e^{-s(1-t)\Omega}e^{-stA}
 =\sum_{ij}p_{ij}e^{-s[(1-t)\mu_i+t\lambda_j]} .
\]
The two lists have equal total mass and first moment. Integrating
the difference against $ds/s^2$ gives the same inequality for
$x\ln x$, since the second derivative of this integral kernel is
$\int_0^\infty e^{-sx}\,ds=1/x$. Equivalently one can first subtract
the value and the tangent at $x=1$ from each exponential. The linear
term $\tr L\ln\Omega$ has the same expansion on both sides, proving
\eqref{eq:gt}.

Combining~\eqref{eq:db}, \eqref{eq:de} and~\eqref{eq:gt} gives
\begin{align}
 2(D_{E_t}-D_{B_t})&\ge\sum_{ij}p_{ij}\mu_i g(z),\label{eq:reduce}\\
 g(z)&=4b d(z)+b(z-1)^2\big[\ell(cz)-\ell(z)\big]-d(1-t+tz).
 \notag
\end{align}
Both $g$ and its first derivative vanish at one. Differentiation
for $z>0$ gives
\begin{equation}\label{eq:curv}
 z g''(z)=1-\frac{t^2z}{1-t+tz}-\frac{t^2}{a}K(cz),\qquad
 K(x)=\frac{x^2-1-2x\ln x}{(x-1)^3}.
\end{equation}
The removable value at one is $1/3$. We verify $zg''(z)\ge1/400$
below. It follows by convexity that $g(z)\ge d(z)/400$ for all
$z\ge0$, including zero by continuity. Together with~\eqref{eq:reduce}
and~\eqref{eq:db}, this proves Lemma~\ref{lem:local}.

\subsection*{A rational certificate for the curvature}

For $x\ge1$, the formula
$K(x)=2\int_0^1 s(1-s)/(1+(x-1)s)\,ds$ gives $K(x)\le1/3$.
Thus the right side of~\eqref{eq:curv} is at least
$1-t-t^2/(3a)>1/400$ at $t=71/100$.

For $0<x\le1$ set $v=(1-x)/(1+x)$. Expanding the logarithm gives
\[
 K(x)=(1+v)\sum_{j=0}^\infty
       \frac{v^{2j}}{(2j+1)(2j+3)}
 \le(1+v)T(v),\qquad
 T(v)=\sum_{j=0}^5\frac{v^{2j}}{(2j+1)(2j+3)}+\frac{v^{12}}{26}.
\]
The tail bound uses telescoping at $v=1$. Put
$L(v)=(1-t)c(1+v)+t(1-v)>0$. After setting $x=cz$, it suffices to
check positivity on $[0,1]$ of the degree-fourteen polynomial
\[
 p(v)=\frac{399}{400}L(v)-t^2(1-v)
       -\frac{t^2}{a}L(v)(1+v)T(v).
\]
For $j=0,1,2,3$ write $p((j+y)/4)=\sum_{i=0}^{14}r_i y^i$.
For each $0\le k\le14$, the Bernstein coefficient
$\sum_{i=0}^k r_i\binom{k}{i}/\binom{14}{i}$ exceeds $1/10000$.
These sixty rational comparisons are reproduced in
\texttt{curvature.py}. Nonnegativity and the partition of unity of
the Bernstein basis complete the verification.

\section{How a symmetric side channel changes the gap}

Let $T$ be an arbitrary memory jointly prepared with the inputs.
For $Y=B_t,E_t$ write
\[
 D_{Y^n T}=D(\rho_{Y^nT}\Vert Y(I/2)^{\otimes n}\otimes\rho_T).
\]
In the proof of Theorem~\ref{th:main}, keep $T$ at every step. This
time drop $B_{>i}$ after bounding $D_{\rm in}$ below by $D_{E_t}$.
The chain rule, using the fixed Pauli diagonals, gives
\begin{equation}\label{eq:memory}
 \Delta_T:=nh-S(E^n|T)+S(B^n|T)
       =D_{E^n T}-D_{B^n T}\ \ge\ \kappa D_{E^n T},
 \qquad \kappa=1/400.
\end{equation}
Here and below $E^n,B^n$ denote the two outputs. For any extension
of the maximally mixed input this implies
$I(B^n:T)\le(1-\kappa)I(E^n:T)$.

A symmetric side channel $M$ has an isometry into two registers
$T,U$ whose range lies in their symmetric subspace. Write
$Q_{\rm ss},P_{\rm ss}$ for the corresponding assisted capacities
\cite{SSW,Smith}. An arbitrary finite side dimension is allowed in
these two quantities.

\begin{theorem}\label{th:side}
Under the hypotheses of Theorem~\ref{th:main}, for every fixed
symmetric side channel $M$,
\[
 Q_n(E_t\otimes M)=nh,\qquad
 P_n(E_t\otimes M)=nh+Q_n(B_t\otimes M).
\]
Consequently
\[
 \boxed{Q_{\rm ss}(E_t)=h,\qquad P_{\rm ss}(E_t)=h+Q_{\rm ss}(B_t).}
\]
\end{theorem}
\begin{proof}
For any joint input let $T$ and $U$ now collect all side outputs.
By exchange symmetry the coherent information towards $E^nT$ is
\[
 S(E^nT)-S(B^nU)=S(E^n|T)-S(B^n|T)=nh-\Delta_T\le nh .
\]
A maximally mixed depolarizing input independent of the side input
attains the bound. In the opposite direction, choose a maximizing
input for $Q_n(B_t\otimes M)$ and average its orbit under Paulis
acting only on the depolarizing inputs. This makes the average input
a product with precisely the required maximally mixed factor. All
letter values in the opposite direction are unchanged. The ensemble
identity in Theorem~\ref{th:main} gives both inequalities for $P_n$.
For the assisted formulas take $n=1$ and the supremum over the
standard symmetric subspace channels, using the single-letter formulas
of \cite[Theorem 2]{SSW} and \cite[Theorem 5]{Smith}.
\end{proof}

The product reference in Lemma~\ref{lem:local} is essential.
Suppose the relative entropy at $E_t$ dominated that at $B_t$ for
every pair of input states with a common memory system, without
restricting the reference. Take a pure-state ensemble on the inputs
of $B_t\otimes M$ and first pass the side input through $M$.
Comparing each resulting letter with the average and then averaging
would give $\chi(X:E_t T)\ge\chi(X:B_t T)$. For each pure letter,
purity and exchange symmetry give $S(E_t T)=S(B_t T)$, so the
average input would have nonpositive coherent information towards
$B_t T$. This would force $Q_{\rm ss}(B_t)=0$, contrary to
\cite{Iyer} for $t>2/3$.

No antidegradable channel increases $Q(E_t)$, by
additivity of $Q_{\rm ss}$ and its vanishing on such channels.
By contrast, for $t=2/3+\delta$ with $\delta>0$ small, the assisted
private gap is $\exp[-\Theta(1/\sqrt\delta)]$ by the bounds of Yan
and Gan~\cite{YG}. For $2/3<t\le0.71$ the private gap is also positive with a
\emph{fixed} side channel, the qubit half-erasure $M_0$, used once per
depolarizing input. Indeed,
under $m$ uses of $M_0$, encoding label $i$ by an excitation at site
$i$ gives entanglement fidelity at least $1/4$ for dimension $m$.
For a surviving set $J$, the contribution from the surviving
excitations is $(|J|/m)^2$ before averaging. Thus $M_0$ has zero
fidelity exponent. The activation criterion of~\cite{YG} and the positivity
$Q_{\rm ss}(B_t)>0$ proved in~\cite{Iyer} give $Q(B_t\otimes M_0)>0$ for every $t>2/3$.
This last argument gives positivity, not the stated rate estimate
for an unrestricted symmetric side channel.

\subsection*{The cost of coherently preparing an optimal ensemble}

Let $\{p_x,\sigma_x\}$ attain $P_n(E_t)$, choose any purifications
$|\phi_x\rangle_{A^nL}$, and prepare
$\sum_x\sqrt{p_x}|x\rangle_R|\phi_x\rangle_{A^nL}$.
The average input is maximally mixed by Theorem~\ref{th:main}.
Use~\eqref{eq:memory} with $T=L$ and weak monotonicity
$I(B^n:L)+I(E^n:L)\le2S(L)$. We obtain
\[
 S(L|B^n)\ge\frac{\kappa}{2-\kappa}S(L),\qquad
 S(L)\ge\sum_x p_x S(\sigma_x)\ge Q_n(B_t).
\]
The last inequality follows because every letter with nonzero
probability maximizes the coherent information of $B_t^{\otimes n}$, which is
bounded by the input entropy. Purity therefore gives
\[
 -S(R|E^n)=nh-S(L|B^n)
 \ \le\ nh-\frac{Q_n(B_t)}{799}.
\]
Whenever the private gain is positive, this preparation followed by
discarding $L$ loses strictly more than that gain, irrespective of the
purifying bases. The unassisted sign question remains the one in
Corollary~\ref{cor:delay}.

\paragraph{AI assistance.}
AI systems contributed substantially to the mathematical arguments,
proof checks and writing of this paper. The claims await independent
human review.

\end{document}